\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.0in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\allowdisplaybreaks

\hypersetup{
  pdftitle={Coloured fibres and counterexamples to the Fox--Kleitman prime-power conjecture},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfkeywords={Arithmetic Ramsey theory, Rado's boundedness conjecture, prime powers, monochromatic linear equations, finite Fourier analysis}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\1}{\mathbf{1}}

\title{\textbf{Coloured fibres and counterexamples to the\\ Fox--Kleitman prime-power conjecture}}
\author{Peiwei Wu\thanks{ORCID: \href{https://orcid.org/0009-0008-3096-1669}{0009-0008-3096-1669}.} \qquad
Qian Peng\thanks{Corresponding author. E-mail: \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}. ORCID: \href{https://orcid.org/0009-0009-2486-2485}{0009-0009-2486-2485}.}}
\date{Version 1.3.0 $\cdot$ 5 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Fox and Kleitman conjectured that a number of colours $K(k)$ depending only on the number of variables suffices to avoid monochromatic solutions in $(\Z/P\Z)^\times$ to any $k$-variable homogeneous linear equation modulo a prime power $P$ whose nonempty coefficient subsums are all nonzero. Mili\'cevi\'c posed an analogous dyadic threshold conjecture over $\Z/2^r\Z$. Fox and Kleitman observed that three colours suffice in two variables; here we show that both conjectures fail at the smallest possible arity $k = 3$, even when all coefficients are pairwise distinct units and all solution coordinates are pairwise distinct.

Using finite Fourier analysis, we prove a difference-set theorem for coloured fibres over $\Z/q\Z$ outside a small exceptional set. For every $R \ge 1$ and sufficiently large prime $p$, this gives a three-variable counterexample modulo $p^2$ and, by shift-word lifting, a four-variable equation with four pairwise distinct unit coefficients whose $R$-colourings of $(\Z/p^2\Z)^\times$ force pairwise distinct monochromatic solutions. Modifying the high digit in \texttt{bufoproover}'s earlier four-face Ramsey construction further achieves both distinctness conditions in three variables via $x + (1+p)y - (1+2p)z \equiv 0 \pmod{p^2}$ (together with the prime-square consequence of $(1,1,-1-p)$). Over $\Z/2^{2m}\Z$, all three families force pairwise distinct monochromatic coordinates outside $2^{m-1}\Z/2^{2m}\Z$ at maximal subsum depth $d = m+1$, consistent with Uygun's depth-dependent bound $1 + (d+1)2^d$. All main theorems are formally verified in Lean~4.
\end{abstract}

\medskip
\noindent\textbf{Keywords:} Arithmetic Ramsey theory, Rado's boundedness conjecture, prime powers, monochromatic linear equations, finite Fourier analysis.

\noindent\textbf{MSC 2020:} Primary 05D10; Secondary 11B75, 43A25.

\section{Introduction}\label{sec:intro}

A homogeneous linear equation $a_1 x_1 + \dots + a_k x_k = 0$ with nonzero integer coefficients is partition regular over $\mathbb{N}$---meaning that every finite colouring of $\mathbb{N}$ admits a monochromatic solution---if and only if some nonempty subset of the coefficients sums to zero \cite{Rado33}. Rado's boundedness conjecture asks for a uniform quantitative converse: does there exist $K(k)$, depending only on the number of variables $k$, such that every $k$-variable equation failing Rado's criterion is avoided by some $K(k)$-colouring of $\mathbb{N}$? While open for $k \ge 4$, the three-variable case was resolved by Fox and Kleitman \cite{FK06} using $p$-adic valuations and colourings of prime-power unit groups.

Motivated by this reduction, two modular analogues of Rado's boundedness conjecture were proposed:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em, itemsep=0.35em]
  \item \emph{Prime-power units (Fox and Kleitman \cite[\S 6.3, Conjecture~5]{FK06}).} Does there exist $K(k)$ such that for every prime power $P = p^j$ and every coefficient vector $(a_1,\dots,a_k) \in \Z^k$ whose nonempty subsums are all nonzero modulo $P$, the unit group $(\Z/P\Z)^\times$ admits a $K(k)$-colouring with no monochromatic solution to $\sum_{i=1}^k a_i x_i \equiv 0 \pmod P$?
  \item \emph{Dyadic rings (Mili\'cevi\'c \cite[Conjecture~11.1]{Mil23}).} Given $r \ge 1$ and coefficients $a_1,\dots,a_k \in \Z/2^r\Z$, let $d \in [0,r]$ be the largest integer such that some nonempty subsum of $a_1,\dots,a_k$ vanishes modulo $2^d$. Does there exist $K(k)$ such that $\Z/2^r\Z$ admits a $K(k)$-colouring in which every coordinate of every monochromatic solution to $\sum_{i=1}^k a_i x_i = 0$ is divisible by $2^{r-d}$?
\end{enumerate}
For $0 \le e \le r$, divisibility by $2^e$ is well defined on residue classes in $\Z/2^r\Z$. Fox and Kleitman \cite[\S 6.3]{FK06} observed that three colours suffice in two variables (whereas two colours fail already for $x \equiv 2y \pmod 7$, whose units $1,2,4$ form a $3$-cycle). The prime-square examples below therefore establish failure at the smallest possible arity $k = 3$.

An earlier public Lean proof by \texttt{bufoproover} \cite{Buf26} refutes Mili\'cevi\'c's dyadic conjecture via the coefficient vector $(1,1,-1-2^h)$. As Proposition~\ref{prop:ramsey} shows, its four-point identity yields a three-variable prime-square counterexample with a repeated coefficient, and modifying only its high digit gives three pairwise distinct unit coefficients in three variables (Proposition~\ref{prop:ramsey-units}). Independently, we establish a general Fourier-analytic difference-set theorem for coloured fibres over cyclic groups with arbitrary fibre-dependent target translates and exceptional sets (Theorem~\ref{thm:fibres}), yielding a three-variable counterexample with one base-divisible coefficient (Theorem~\ref{thm:three}) and a four-variable shift-word lift with four pairwise distinct unit coefficients (Theorem~\ref{thm:four}).

\begin{theorem}\label{thm:three}
Fix an integer $R \ge 1$ and set
\[
  a(q) = (q,\, 1,\, -1 - 2q).
\]
\begin{enumerate}[label=(\arabic*), leftmargin=2.2em, itemsep=0.3em]
  \item For every sufficiently large prime $p$, all seven nonempty subsums of $a(p)$ are nonzero modulo $p^2$, yet every $R$-colouring of $(\Z/p^2\Z)^\times$ contains pairwise distinct monochromatic $x,y,z$ satisfying
  \[
    px + y - (1+2p)z \equiv 0 \pmod{p^2}.
  \]
  \item For every sufficiently large integer $m$ and $q = 2^m$, the maximal dyadic subsum depth of $a(q)$ modulo $2^{2m}$ is $d = m+1$, yet every $R$-colouring of $\Z/2^{2m}\Z$ contains a monochromatic solution $(x,y,z)$ to $qx + y - (1+2q)z \equiv 0 \pmod{2^{2m}}$ with pairwise distinct coordinates, none divisible by $2^{m-1}$.
\end{enumerate}
\end{theorem}

In Theorem~\ref{thm:three}, the first entry of $a(q)$ is a zero-divisor modulo $q^2$, which is permissible since Fox and Kleitman's unit restriction applies only to the variables. Theorem~\ref{thm:four} removes this feature as well: all four coefficients are pairwise distinct units modulo $q^2$ (hence also distinct integers), and the forced monochromatic solutions retain four pairwise distinct coordinates.

\begin{theorem}\label{thm:four}
Fix an integer $R \ge 1$ and set
\[
  a'(q) = (1 + 4q,\, -1 - 3q,\, 1,\, -1 - 2q).
\]
For every $q \ge 8$, the four entries of $a'(q)$ are pairwise distinct units modulo $q^2$, all fifteen nonempty subsums are nonzero modulo $q^2$, and when $q = 2^m$ ($m \ge 3$) the maximal dyadic subsum depth modulo $2^{2m}$ is $d = m+1$. Then:
\begin{enumerate}[label=(\arabic*), leftmargin=2.2em, itemsep=0.3em]
  \item For every sufficiently large prime $p$, every $R$-colouring of $(\Z/p^2\Z)^\times$ yields a monochromatic solution $x = (x_1,x_2,x_3,x_4)$ to $a'(p) \cdot x \equiv 0 \pmod{p^2}$ with pairwise distinct coordinates.
  \item For every sufficiently large integer $m$ and $q = 2^m$, every $R$-colouring of $\Z/2^{2m}\Z$ yields a monochromatic solution $x = (x_1,x_2,x_3,x_4)$ to $a'(q) \cdot x \equiv 0 \pmod{2^{2m}}$ with pairwise distinct coordinates, none divisible by $2^{m-1}$.
\end{enumerate}
\end{theorem}

For comparison, we record how the four-point Ramsey identity from \cite{Buf26} transfers to prime-square units.

\begin{proposition}[Ramsey construction on prime-square units]\label{prop:ramsey}
For every integer $R \ge 1$ and every sufficiently large prime $p$, all seven nonempty subsums of $(1, 1, -1-p)$ are nonzero modulo $p^2$, yet every $R$-colouring of $(\Z/p^2\Z)^\times$ contains pairwise distinct monochromatic $x,y,z$ satisfying $x + y - (1+p)z \equiv 0 \pmod{p^2}$.
\end{proposition}

\begin{proof}
By hypergraph Ramsey's theorem, choose $N \ge 5$ so that every $R$-colouring of the $4$-element subsets of an $N$-element set admits a monochromatic $5$-element subset. Let $S = \{2^j : 0 \le j < N\}$ and take any prime $p > 2^N$. Given an $R$-colouring of $(\Z/p^2\Z)^\times$, assign to each increasing quadruple $a < b < c < e$ in $S$ the colour of
\[
  F(a,b,c,e) = c - b + p(e - a) \pmod{p^2};
\]
since $0 < c - b < p$, every such residue lies in $(\Z/p^2\Z)^\times$. On a monochromatic $5$-tuple $a < b < m < c < e$ in $S$, set
\[
  x = F(a,b,m,c), \qquad y = F(b,m,c,e), \qquad z = F(a,b,c,e).
\]
Expanding gives $x + y - (1+p)z = -p^2(e - a) \equiv 0 \pmod{p^2}$. Since $c \ge 2m$, the low digits satisfy $0 < m - b < c - m < c - b < p$, so $x, y, z$ are pairwise distinct monochromatic units. The seven nonempty subsums of $(1,1,-1-p)$ are $1, 1, -1-p, 2, -p, -p, 1-p$, all nonzero modulo $p^2$ for $p \ge 3$.
\end{proof}

Modifying only the high digit of the same four-face Ramsey map removes the repeated coefficient and attains both distinctness conditions already in three variables.

\begin{proposition}[Three distinct unit coefficients at minimal arity]\label{prop:ramsey-units}
Fix an integer $R \ge 1$ and set $b(q) = (1,\, 1+q,\, -1-2q)$.
\begin{enumerate}[label=(\arabic*), leftmargin=2.2em, itemsep=0.3em]
  \item For every sufficiently large prime $p$, the entries of $b(p)$ are pairwise distinct units modulo $p^2$ with all seven nonempty subsums nonzero modulo $p^2$, yet every $R$-colouring of $(\Z/p^2\Z)^\times$ contains pairwise distinct monochromatic units $x,y,z$ satisfying
  \[
    x + (1+p)y - (1+2p)z \equiv 0 \pmod{p^2}.
  \]
  \item For every sufficiently large integer $m$ and $q = 2^m$, the entries of $b(q)$ are pairwise distinct units modulo $2^{2m}$ with maximal dyadic subsum depth $d = m + 1$, yet every $R$-colouring of $\Z/2^{2m}\Z$ contains pairwise distinct monochromatic $x,y,z$ satisfying $x + (1+q)y - (1+2q)z \equiv 0 \pmod{2^{2m}}$, none divisible by $2^{m-1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Choose $N \ge 5$ by hypergraph Ramsey's theorem so that every $R$-colouring of the $4$-subsets of an $N$-element set yields a monochromatic $5$-subset, put $S = \{2^j : 0 \le j < N\}$, and take $q > 2^{N+1}$. Following the four-face indexing of \cite{Buf26}, assign to each quadruple $a < b < c < e$ in $S$ the colour of
\[
  F(a,b,c,e) = c - b + q(b + e - 2a) \pmod{q^2}.
\]
Its low digit $c - b$ lies strictly between $0$ and $q/2$, so every value lies in $(\Z/p^2\Z)^\times$ when $q = p$ is prime, and avoids $2^{m-1}\Z/2^{2m}\Z$ when $q = 2^m$. On a monochromatic $5$-tuple $a < b < m' < c < e$ in $S$, put $x = F(a,b,m',c)$, $y = F(b,m',c,e)$, and $z = F(a,b,c,e)$ before reduction modulo $q^2$. Expanding gives the exact integer identity
\[
  x + (1+q)y - (1+2q)z = q^2(4a - 4b + m' - e) \equiv 0 \pmod{q^2}.
\]
Because $c \ge 2m'$ and $b > 0$, the low digits satisfy $0 < m' - b < c - m' < c - b < q/2$, making $x, y, z$ pairwise distinct monochromatic residues in the required domain.

For $q \ge 4$, each entry of $b(q)$ is congruent to $\pm 1 \pmod q$ and is hence a unit modulo $q^2$; the two entries $\equiv 1 \pmod q$ differ by $q \not\equiv 0 \pmod{q^2}$, so all three coefficients are pairwise distinct modulo $q^2$. Their seven nonempty subsums are
\[
  1, \quad 1+q, \quad -1-2q, \quad 2+q, \quad -2q, \quad -q, \quad 1-q,
\]
all nonzero modulo $q^2$. When $q = 2^m$ ($m \ge 2$), the odd entries have $2$-adic valuation $0$, $2+q$ has valuation $1$, and $-q, -2q$ have valuations $m, m+1$, giving maximal depth $d = m+1$.
\end{proof}

More generally, for any integers $\alpha, \beta, \gamma$, taking $F(a,b,c,e) = c - b + q\bigl((\alpha-\gamma)a + (\beta-\alpha)b + (\gamma-\beta)e\bigr)$ makes both the constant and $q$-linear parts of $(1+\alpha q)x + (1+\beta q)y - (1+\gamma q)z$ cancel identically on the same three faces; $(0,0,1)$ recovers Proposition~\ref{prop:ramsey} and $(0,1,2)$ gives Proposition~\ref{prop:ramsey-units}.

\begin{remark}[Scope and related work]\label{rem:scope}
Conjecture~5 appears on p.~13 of Fox and Kleitman's public author manuscript \cite{FK06}, and Mili\'cevi\'c recalls this unit-domain formulation immediately before his dyadic conjecture \cite[p.~23]{Mil23}. Uygun's preprint \cite[Theorem~1]{Uyg26} establishes a dyadic colouring bound of $1 + (d+1)2^d$ for $d < r$; because this bound grows with the maximal subsum depth $d$ rather than depending solely on the arity $k$, it is consistent with Theorems~\ref{thm:three}--\ref{thm:four} and Proposition~\ref{prop:ramsey-units}, where $d = m+1$ grows with $m$ at fixed arity. Proposition~\ref{prop:ramsey-units} achieves distinct unit coefficients and distinct coordinates at the minimal arity $k = 3$ for its specific coefficient family, whereas the Fourier-analytic Theorem~\ref{thm:fibres} applies to arbitrary admissible endomorphisms $K, J$ and exceptional fibre sets $E$. Finally, Green's prime-modulus problem over $\F_p^\times$ \cite[Problem~21, pp.~13--14]{Green} and Rado's integer boundedness conjecture for $k \ge 4$ remain open: modulo $p$, the first entry of $a(p)$ vanishes, $a'(p)$ has $(1+4p)+(-1-3p) \equiv 0$, and both $(1,1,-1-p)$ and $b(p)$ have $1+(-1) \equiv 0$.
\end{remark}

\section{A difference-set lemma for coloured fibres}\label{sec:fibres}

Let $G = \Z/q\Z$. Writing each residue class modulo $q^2$ uniquely in base $q$ as $t + qu$ with $t, u \in \{0,1,\dots,q-1\}$ identifies $\Z/q^2\Z$ with the grid $G \times G$, whose $t$-th fibre consists of all residues with low digit $t$. Substituting
\[
  x = s + qb, \qquad y = t + qv, \qquad z = t + qu
\]
into $qx + y - (1+2q)z$ cancels the low digits of $y$ and $z$ and leaves
\begin{equation}\label{eq:digit-id}
  qx + y - (1+2q)z = q(s + v - u - 2t) + q^2(b - 2u).
\end{equation}
Modulo $q^2$, the high digit $b$ of $x$ drops out: once we find two distinct equal-coloured high digits $u, v$ in some fibre $t$ such that the target fibre $s \equiv 2t + u - v \pmod q$ also contains elements of that colour, every choice of $b$ of that colour in fibre $s$ completes a monochromatic solution. For instance, when $q = 5$, taking $t = 1$, $u = 1$, $v = 0$ gives $y = 1$, $z = 6$, and $s = 3$, so $x = 3 + 5b$ satisfies $5x + y - 11z \equiv 0 \pmod{25}$ for every $b$.

An adversarial colouring can try to block \eqref{eq:digit-id} either by spacing out colours within individual fibres or by omitting the dominant colour of fibre $t$ from the translated target fibre $2t + u - v$. Although the dominant colour class $B_t$ in fibre $t$ is dense, its difference set $B_t - B_t$ is centred at $0$, whereas the target shifts by $2t$ as $B_t$ varies arbitrarily with $t$. Theorem~\ref{thm:fibres} overcomes this moving-fibre shift uniformly in $q$.

For $A \subseteq G$, write $\mu(A) = |A|/q$, and let $\E_x$ denote the uniform expectation over $x \in G$.

\begin{theorem}[Coloured fibres]\label{thm:fibres}
For every pair of positive integers $R$ and $\Delta$, there exist $\varepsilon > 0$ and $Q \ge 1$ with the following property. Let $q \ge Q$, let $K, J \colon G \to G$ be additive endomorphisms of $G = \Z/q\Z$ with $|\ker K| \le \Delta$, and let $E \subseteq G$ satisfy $\mu(E) \le \varepsilon$. Then for every $R$-colouring $\chi \colon (G \setminus E) \times G \to \{1,\dots,R\}$, there exist $s, t \in G \setminus E$, distinct elements $u, v \in G$, and a colour $i \in \{1,\dots,R\}$ such that
\begin{equation}\label{eq:fibre-hit}
  Ks = Jt + u - v, \qquad \chi(t,u) = \chi(t,v) = i, \qquad \bigl|\{b \in G : \chi(s,b) = i\}\bigr| \ge \frac{q}{R}.
\end{equation}
\end{theorem}

Theorem~\ref{thm:fibres} permits $s = t$; since $\varepsilon$ and $Q$ depend only on $R$ and $\Delta$, the modulus $q$ may be chosen independently of the colouring. Figure~\ref{fig:fibres} illustrates the fibre geometry and the two-scale colour-elimination mechanism.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth, font=\footnotesize]
  \begin{scope}[shift={(0,0)}]
    \node[anchor=south, font=\small\bfseries] at (3.20, 4.78) {(a) Fibre grid $(G \setminus E) \times G$};

    \draw[thick, black!75] (0.45, 0.78) rectangle (6.05, 4.18);

    \node[rotate=90, font=\scriptsize, black!80] at (0.16, 2.48) {high digit $u \in G$};
    \node[font=\scriptsize, black!80] at (3.25, 0.25) {low digit $t \in G = \Z/q\Z$};

    \fill[gray!18] (0.45, 0.78) rectangle (0.82, 4.18);
    \draw[dashed, gray!75] (0.82, 0.78) -- (0.82, 4.18);
    \node[font=\scriptsize, black!70] at (0.635, 2.48) {$E$};
    \node[font=\scriptsize, black!65] at (0.635, 0.57) {excl.};

    \fill[blue!6] (2.02, 0.78) rectangle (2.40, 4.18);
    \draw[blue!45!black] (2.02, 0.78) rectangle (2.40, 4.18);
    \fill[blue!18] (2.02, 1.52) rectangle (2.40, 2.22);
    \fill[blue!18] (2.02, 3.02) rectangle (2.40, 3.82);
    \draw[blue!55!black] (2.02, 1.52) rectangle (2.40, 2.22);
    \draw[blue!55!black] (2.02, 3.02) rectangle (2.40, 3.82);
    \node[font=\scriptsize, blue!65!black] at (2.21, 4.33) {$t \in A_i$};
    \node[font=\scriptsize, black!80] at (2.21, 0.57) {$t$};
    \node[font=\scriptsize, blue!70!black] at (2.21, 2.62) {$B_t$};

    \fill[blue!65!black] (2.21, 3.42) circle (2.0pt);
    \fill[blue!65!black] (2.21, 1.87) circle (2.0pt);
    \node[anchor=east, font=\scriptsize, blue!70!black] at (1.97, 3.42) {$z = t+qu$};
    \node[anchor=east, font=\scriptsize, blue!70!black] at (1.97, 1.87) {$y = t+qv$};

    \draw[<->, semithick, blue!60!black] (2.54, 1.87) -- (2.54, 3.42);
    \node[anchor=west, font=\scriptsize, blue!70!black, align=left] at (2.57, 2.64) {$u-v$\\[-2pt]$\neq 0$};

    \fill[blue!6] (5.42, 0.78) rectangle (5.80, 4.18);
    \draw[blue!45!black] (5.42, 0.78) rectangle (5.80, 4.18);
    \fill[blue!18] (5.42, 2.12) rectangle (5.80, 3.68);
    \draw[blue!55!black] (5.42, 2.12) rectangle (5.80, 3.68);
    \node[font=\scriptsize, blue!65!black] at (5.61, 4.33) {$s \in A_i$};
    \node[font=\scriptsize, black!80] at (5.61, 0.57) {$s$};
    \node[font=\scriptsize, blue!70!black] at (5.61, 3.92) {$B_s$};

    \fill[blue!65!black] (5.61, 2.78) circle (2.0pt);
    \node[anchor=east, font=\scriptsize, blue!70!black] at (5.35, 2.84) {$x = s+qb$};
    \node[anchor=east, font=\scriptsize, black!70] at (5.35, 2.40) {$b \notin \{u,v\}$};
    \node[anchor=east, font=\scriptsize, black!70] at (5.35, 3.42) {$|B_s| \ge q/R$};

    \draw[->, thick, teal!65!black] (2.48, 1.28) -- (5.34, 1.28);
    \node[anchor=south, font=\scriptsize, teal!65!black] at (3.91, 1.30) {$Ks = Jt + u - v$};
    \node[anchor=north, font=\scriptsize, black!70] at (3.91, 1.26) {($s \equiv 2t + u - v$)};
  \end{scope}

  \begin{scope}[shift={(6.45,0)}]
    \node[anchor=south, font=\small\bfseries] at (4.20, 4.78) {(b) Two-scale elimination (Theorem~\ref{thm:fibres})};

    \node[draw=black!55, fill=gray!6, rounded corners=2pt, text width=7.55cm, align=center, inner sep=3.5pt, font=\scriptsize] (stageC) at (4.15, 4.30)
      {\textbf{Stage $j$:} $C \subseteq G$, \ $\mu(C) \ge \beta_j$,\\ $C - C \subseteq E \cup \bigcup_{i \in I} A_i$ \ ($|I|=R-j$)};

    \node[draw=teal!65!black, fill=teal!6, rounded corners=2pt, text width=7.55cm, align=center, inner sep=3.5pt, font=\scriptsize] (refCp) at (4.15, 3.24)
      {\textbf{Circle bins on $\Gamma$:} $C' \subseteq C$ ($\mu(C') \ge \beta_{j+1}$)\\ $|e_k(Jt)-1| \le \eta_j$ for all $t \in C'-C'$, $k \in \Gamma$};

    \draw[->, semithick, black!70] (stageC.south) -- (refCp.north);

    \node[draw=blue!55!black, fill=blue!6, rounded corners=2pt, text width=2.65cm, align=center, inner sep=3.5pt, font=\scriptsize] (case1) at (1.70, 2.02)
      {\textbf{Case 1:} $\exists\, i \in I$ with\\ $A_i \cap (C' - C') = \varnothing$};

    \node[draw=blue!65!black, fill=blue!12, rounded corners=2pt, text width=2.65cm, align=center, inner sep=3.5pt, font=\scriptsize] (next) at (1.70, 0.50)
      {$C \leftarrow C'$, $I \leftarrow I \setminus \{i\}$\\ (advance $j \mapsto j+1$)};

    \node[draw=orange!70!black, fill=orange!7, rounded corners=2pt, text width=4.55cm, align=center, inner sep=3.5pt, font=\scriptsize] (case2) at (5.65, 2.02)
      {\textbf{Case 2:} $\forall\, i \in I$, pick $t_i \in A_i \cap (C'-C')$;\\ Lemma~\ref{lem:shift}: $F_{KA_i}(B_{t_i};0) \le \tfrac{1}{q}+\eta_j$};

    \node[draw=red!65!black, fill=red!6, rounded corners=2pt, text width=4.55cm, align=center, inner sep=3.5pt, font=\scriptsize] (contra) at (5.65, 0.50)
      {Intersect with \emph{large} $KC$:\\ $D = KC \cap \bigcap_{i\in I}(B_{t_i}+g_i)$\\ $\kappa_j^2 \le \mu(D)^2 < \tfrac{1}{2}\kappa_j^2$ \ ($\bot$)};

    \draw[->, semithick, blue!60!black] (refCp.south -| case1.north) -- (case1.north);
    \draw[->, semithick, blue!65!black] (case1.south) -- (next.north);

    \draw[->, semithick, orange!70!black] (refCp.south -| case2.north) -- (case2.north);
    \draw[->, semithick, red!65!black] (case2.south) -- (contra.north);

    \draw[->, dashed, semithick, black!65] (stageC.east) -- ++(0.26,0) |- (contra.east)
      node[pos=0.25, right, font=\scriptsize, black!75, align=left] {uses\\$KC$};
  \end{scope}
\end{tikzpicture}
\caption{Coloured-fibre mechanism. (a)~In $(G \setminus E) \times G$, Theorem~\ref{thm:fibres} supplies a target fibre $s \in A_i$ with $Ks = Jt + u - v$ from two equal-coloured digits $u \neq v$ in fibre $t \in A_i$, where any third digit $b \notin \{u,v\}$ of colour $i$ completes a distinct-coordinate solution (the diagram depicts the application $K = \mathrm{id}$, $J = 2\,\mathrm{id}$, where $s \equiv 2t + u - v$ is uniquely determined). (b)~In Theorem~\ref{thm:fibres}, $C'$ controls Fourier shifts $Jt_i$ on $\Gamma$, while $D$ intersects translates of $B_{t_i}$ with $KC$ rather than $KC'$, avoiding circular dependence between $\eta_j$ and $\beta_{j+1}$.}\label{fig:fibres}
\end{figure}

For $A, B \subseteq G$ and $z \in G$, define the normalized difference count
\[
  F_A(B; z) = q^{-2} \sum_{u,v \in B} \1_A(z + u - v).
\]
For $k \in G$, let $e_k(x) = \exp(2\pi i kx/q)$ be the additive characters of $G$, and normalize the Fourier transform of $f \colon G \to \C$ by $\widehat{f}(k) = \E_x f(x)\overline{e_k(x)}$. Character orthogonality gives $f(x) = \sum_{k \in G} \widehat{f}(k) e_k(x)$ and $\sum_{k \in G} |\widehat{f}(k)|^2 = \E_x |f(x)|^2$. Expanding $\1_A(z + u - v)$ in characters yields
\begin{equation}\label{eq:fourier-rep}
  F_A(B; z) = \sum_{k \in G} \widehat{\1_A}(k)\, e_k(z)\, |\widehat{\1_B}(k)|^2,
  \qquad
  \sum_{k \in G} |\widehat{\1_B}(k)|^2 = \mu(B).
\end{equation}
This representation yields a shift-stability bound uniform over all $B \subseteq G$.

\begin{lemma}[Fourier shift stability]\label{lem:shift}
Let $A \subseteq G$, $z \in G$, and $0 < \eta \le 1$. Suppose that $|e_k(z) - 1| \le \eta$ for every frequency $k \in G$ satisfying $|\widehat{\1_A}(k)| > \eta/2$. Then, for every subset $B \subseteq G$,
\begin{equation}\label{eq:shift-est}
  \bigl|F_A(B; z) - F_A(B; 0)\bigr| \le \eta.
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:fourier-rep} and the triangle inequality,
\[
  \bigl|F_A(B; z) - F_A(B; 0)\bigr|
  \le \sum_{k \in G} |\widehat{\1_A}(k)|\, |e_k(z) - 1|\, |\widehat{\1_B}(k)|^2.
\]
For every $k \in G$, we have $|\widehat{\1_A}(k)| \le 1$ and $|e_k(z) - 1| \le 2$. If $|\widehat{\1_A}(k)| > \eta/2$, the hypothesis gives $|\widehat{\1_A}(k)|\,|e_k(z)-1| \le \eta$; otherwise $|\widehat{\1_A}(k)|\,|e_k(z)-1| \le (\eta/2)\cdot 2 = \eta$. Summing against the weights $|\widehat{\1_B}(k)|^2$, which sum to $\mu(B) \le 1$, yields \eqref{eq:shift-est}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fibres}]
Fix $R, \Delta \ge 1$. We specify all quantitative parameters in advance, independently of $q$ and $\chi$. Set $\delta = 1/R$, $\beta_0 = 1$, and $\kappa_j = \beta_j \delta^R / \Delta$ for $0 \le j \le R$. Define recursively for $0 \le j < R$:
\begin{equation}\label{eq:params}
  \eta_j = \frac{\kappa_j^2}{4R},
  \qquad
  N_j = R\left\lceil \frac{4}{\eta_j^2}\right\rceil,
  \qquad
  \beta_{j+1} = \beta_j M_j^{-N_j},
\end{equation}
where $M_j \ge 1$ is the size of a fixed finite cover of the unit circle $S^1 \subset \C$ by open chordal balls of radius $\eta_j/2$ (by compactness of $S^1$). Assigning each point of $S^1$ to the first ball containing it partitions $S^1$ into $M_j$ bins of chordal diameter at most $\eta_j$. Note that $0 < \beta_{j+1} \le \beta_j \le 1$, $0 < \kappa_R \le \kappa_j \le \beta_j \le 1$, and $0 < \eta_j < 1$ for all $j$. Put
\[
  \varepsilon = \frac{\kappa_R^2}{8},
\]
and choose $Q \ge 1$ large enough that $R/q < \kappa_R^2/8$ for all $q \ge Q$.

Suppose for contradiction that for some $q \ge Q$, endomorphisms $K, J$ with $|\ker K| \le \Delta$, exceptional set $E$ with $\mu(E) \le \varepsilon$, and $R$-colouring $\chi$ of $(G \setminus E) \times G$, condition \eqref{eq:fibre-hit} fails. For each $t \in G \setminus E$, choose a colour appearing at least $q/R$ times in fibre $t$. Let $A_i \subseteq G \setminus E$ be the set of fibres assigned colour $i$ ($1 \le i \le R$), and for $t \in A_i$ let $B_t = \{u \in G : \chi(t,u) = i\}$. Then $A_1,\dots,A_R$ partition $G \setminus E$ and $\mu(B_t) \ge \delta$ for every $t \in G \setminus E$.

Since \eqref{eq:fibre-hit} fails, no pair of distinct $u, v \in B_t$ ($t \in A_i$) satisfies $Jt + u - v \in KA_i$, as any such pair would yield $s \in A_i$ fulfilling \eqref{eq:fibre-hit}. Only diagonal pairs $u = v$ contribute to $F_{KA_i}(B_t; Jt)$, whence
\begin{equation}\label{eq:diag-bound}
  F_{KA_i}(B_t; Jt) \le \frac{1}{q} \qquad \text{for all } 1 \le i \le R \text{ and } t \in A_i.
\end{equation}

We construct recursively for $j = 0,1,\dots,R$ a subset $C \subseteq G$ and an active colour set $I \subseteq \{1,\dots,R\}$ of size $|I| = R - j$ satisfying
\begin{equation}\label{eq:inv}
  \mu(C) \ge \beta_j,
  \qquad
  C - C \subseteq E \cup \bigcup_{i \in I} A_i.
\end{equation}
For $j = 0$, take $C = G$ and $I = \{1,\dots,R\}$.

Given $C$ and $I$ at stage $j < R$, set
\[
  \Gamma = \bigl\{k \in G : |\widehat{\1_{KA_i}}(k)| > \eta_j/2 \text{ for some } i \in I\bigr\}.
\]
By Parseval's identity \eqref{eq:fourier-rep}, each $KA_i$ has fewer than $4/\eta_j^2$ frequencies with $|\widehat{\1_{KA_i}}(k)| > \eta_j/2$, so $|\Gamma| \le |I|\lceil 4/\eta_j^2 \rceil \le N_j$. Classify each $x \in C$ by the tuple of circle bins containing $e_k(Jx)$ for $k \in \Gamma$. Since at most $M_j^{|\Gamma|} \le M_j^{N_j}$ tuples arise, the pigeonhole principle produces $C' \subseteq C$ with
\[
  \mu(C') \ge \mu(C) M_j^{-N_j} \ge \beta_j M_j^{-N_j} = \beta_{j+1}
\]
such that for all $x, y \in C'$ and $t = x - y$,
\[
  |e_k(Jt) - 1| = |e_k(Jx) - e_k(Jy)| \le \eta_j \qquad \text{for every } k \in \Gamma.
\]

If some active colour $i \in I$ satisfies $A_i \cap (C' - C') = \varnothing$, replacing $(C, I)$ by $(C', I \setminus \{i\})$ preserves \eqref{eq:inv} and completes stage $j+1$.

Suppose instead that $A_i \cap (C' - C') \neq \varnothing$ for every $i \in I$. Pick $t_i \in A_i \cap (C' - C')$ for each $i \in I$. By Lemma~\ref{lem:shift} and \eqref{eq:diag-bound},
\begin{equation}\label{eq:zero-bound}
  F_{KA_i}(B_{t_i}; 0) \le F_{KA_i}(B_{t_i}; Jt_i) + \eta_j \le \frac{1}{q} + \eta_j \qquad (i \in I).
\end{equation}
We now intersect translates of the sets $B_{t_i}$ with the \emph{original} set $KC$ rather than $KC'$, avoiding circular dependence between $\eta_j$ and the density of $C'$. As $(g_i)_{i \in I}$ ranges over $G^I$, each element of $KC$ lies in $KC \cap \bigcap_{i \in I}(B_{t_i} + g_i)$ for exactly $\prod_{i \in I}|B_{t_i}|$ tuples, giving
\[
  \sum_{(g_i) \in G^I} \Bigl|KC \cap \bigcap_{i \in I}(B_{t_i} + g_i)\Bigr|
  = |KC| \prod_{i \in I} |B_{t_i}|.
\]
Hence some tuple $(g_i)_{i \in I}$ yields $D := KC \cap \bigcap_{i \in I}(B_{t_i} + g_i)$ with
\begin{equation}\label{eq:D-size}
  \mu(D) \ge \mu(KC) \prod_{i \in I} \mu(B_{t_i}) \ge \frac{\mu(C)}{\Delta}\,\delta^{|I|} \ge \frac{\beta_j}{\Delta}\,\delta^R = \kappa_j,
\end{equation}
where $\mu(KC) \ge \mu(C)/\Delta$ holds because every fibre of $K$ has size at most $|\ker K| \le \Delta$.

On the other hand, since $D \subseteq KC$, every $(u, v) \in D \times D$ has $u - v \in K(C - C) \subseteq KE \cup \bigcup_{i \in I} KA_i$ by \eqref{eq:inv}. Summing $\1_{D \times D}(u,v) \le \1_{KE}(u-v) + \sum_{i \in I} \1_{KA_i}(u-v)$ over $D \times D$ and dividing by $q^2$ gives
\[
  \mu(D)^2 \le F_{KE}(D; 0) + \sum_{i \in I} F_{KA_i}(D; 0).
\]
Each prescribed difference in $KE$ arises from at most $|D| \le q$ ordered pairs in $D \times D$, so $F_{KE}(D; 0) \le \mu(KE) \le \mu(E)$. For each $i \in I$, we have $D \subseteq B_{t_i} + g_i$, and shifting both coordinates by $-g_i$ preserves differences, so $F_{KA_i}(D; 0) \le F_{KA_i}(B_{t_i}; 0)$. Combining these estimates with \eqref{eq:zero-bound} and \eqref{eq:D-size}, and using $\mu(E) \le \varepsilon = \kappa_R^2/8$, $R/q < \kappa_R^2/8$, and $R\eta_j = \kappa_j^2/4$, we obtain
\[
  \kappa_j^2 \le \mu(D)^2 \le \mu(E) + |I|\left(\frac{1}{q} + \eta_j\right)
  < \frac{\kappa_R^2}{4} + \frac{\kappa_j^2}{4} \le \frac{\kappa_j^2}{2},
\]
a contradiction.

Thus the induction reaches $j = R$, where $I = \varnothing$, $\mu(C) \ge \beta_R > 0$, and $C - C \subseteq E$. Fixing $c_0 \in C$ gives $C - c_0 \subseteq C - C \subseteq E$, so $\mu(E) \ge \mu(C) \ge \beta_R$. Yet $\kappa_R \le \beta_R \le 1$ gives $\mu(E) \le \varepsilon = \kappa_R^2/8 \le \beta_R/8 < \beta_R$, a contradiction.
\end{proof}

\section{Three-variable counterexamples}\label{sec:three}

\begin{proof}[Proof of Theorem~\ref{thm:three}]
Apply Theorem~\ref{thm:fibres} with $\Delta = 1$ to obtain $\varepsilon > 0$ and $Q \ge 1$, increasing $Q$ if necessary so that $Q > 2R$. For any $q \ge Q$, let $G = \Z/q\Z$, $K = \mathrm{id}_G$, and $Jt = 2t$, and let $E \subseteq G$ satisfy $\mu(E) \le \varepsilon$. Given an $R$-colouring of the residues modulo $q^2$ whose base-$q$ low digits avoid $E$, Theorem~\ref{thm:fibres} provides $s, t \notin E$, distinct $u, v \in G$, and a colour $i$ satisfying $s = 2t + u - v$ in $G$, $\chi(t,u) = \chi(t,v) = i$, and $|\{b \in G : \chi(s,b) = i\}| \ge q/R > 2$.

Choose $b \in G \setminus \{u,v\}$ with $\chi(s,b) = i$, and set $x = s + qb$, $y = t + qv$, and $z = t + qu$ in $\Z/q^2\Z$. Because $b, v, u \in \{0,\dots,q-1\}$ are pairwise distinct, the residues $x, y, z$ are pairwise distinct (even if $s = t$). By \eqref{eq:digit-id}, $(x,y,z)$ is a monochromatic solution to $qx + y - (1+2q)z \equiv 0 \pmod{q^2}$ with all low digits outside $E$.

Table~\ref{tab:subsums3} lists the seven nonempty coefficient subsums of $a(q) = (q, 1, -1-2q)$. For $q \ge 3$, every subsum is a nonzero integer strictly between $-q^2$ and $q^2$, hence nonzero modulo $q^2$.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{cll}
\toprule
Size & Nonempty subsums of $a(q)$ & $2$-adic valuation ($q = 2^m$, $m \ge 2$) \\
\midrule
$1$ & $q,\; 1,\; -1 - 2q$ & $m,\; 0,\; 0$ \\
$2$ & $q + 1,\; -1 - q,\; -2q$ & $0,\; 0,\; m+1$ \\
$3$ & $-q$ & $m$ \\
\bottomrule
\end{tabular}
\caption{Nonempty coefficient subsums of $a(q) = (q, 1, -1-2q)$ and their $2$-adic valuations.}\label{tab:subsums3}
\end{table}

\begin{enumerate}[label=(\arabic*), leftmargin=2.2em, itemsep=0.35em]
  \item \emph{Prime-power units.} Take $q = p$ prime and $E = \{0\}$. The residues modulo $p^2$ with low digit outside $E$ form precisely $(\Z/p^2\Z)^\times$, and $\mu(E) = 1/p \le \varepsilon$ for $p \ge \max(Q, 3, \varepsilon^{-1})$.
  \item \emph{Dyadic rings.} Take $q = 2^m$ with $m \ge 2$. By Table~\ref{tab:subsums3}, the maximal $2$-adic valuation among nonempty subsums is $d = m + 1 < 2m$, attained by $-2q$, so $2^{2m - d} = 2^{m-1} = q/2$. A residue $t + qu \pmod{q^2}$ is divisible by $q/2$ if and only if $t \in E := \{0, q/2\}$, which has density $\mu(E) = 2/q \le \varepsilon$ whenever $2^m \ge \max(Q, 4, 2\varepsilon^{-1})$. Every coordinate of $(x,y,z)$ therefore avoids divisibility by $2^{m-1}$. \qedhere
\end{enumerate}
\end{proof}

\section{Four distinct unit coefficients}\label{sec:four}

Splitting $q = (1+4q) + (-1-3q)$ expresses the nonunit coefficient of $a(q)$ as a sum of two units, while naively repeating $x$ would violate coordinate distinctness. We separate the repeated coordinate by lifting any $R$-colouring to a finite shift-word colouring along multiples of $q$ and applying Theorem~\ref{thm:three} to the enlarged palette.

\begin{proof}[Proof of Theorem~\ref{thm:four}]
Let $X \subseteq \Z/q^2\Z$ denote $(\Z/p^2\Z)^\times$ in case~(1) ($q = p$ prime) and $\{x \in \Z/2^{2m}\Z : 2^{m-1} \nmid x\}$ in case~(2) ($q = 2^m$, $m \ge 3$). In both cases $X$ is invariant under translation by $q$: adding $q$ preserves the residue modulo $p$ and divisibility by $2^{m-1} = q/2$.

Fix $R \ge 1$ and put $L = 5R$. Given an $R$-colouring $\chi \colon X \to \{1,\dots,R\}$, define $\widetilde{\chi} \colon X \to \{1,\dots,R\}^L$ by
\[
  \widetilde{\chi}(x) = \bigl(\chi(x + qj)\bigr)_{0 \le j < L}.
\]
In case~(2), extend $\widetilde{\chi}$ arbitrarily to $\Z/q^2\Z$ using the same palette of size $R^L$. Choose $q \ge \max(L, 8)$ large enough that Theorem~\ref{thm:three} applies to palette size $R^L$; in both cases this gives pairwise distinct $x, y, z \in X$ with $\widetilde{\chi}(x) = \widetilde{\chi}(y) = \widetilde{\chi}(z)$ and $qx + y - (1+2q)z \equiv 0 \pmod{q^2}$.

Since $L = 5R$, some colour $c \in \{1,\dots,R\}$ occurs in at least five coordinates of the common word $\widetilde{\chi}(x)$. Fix one such index $e \in \{0,\dots,L-1\}$ and let $f \in \{0,\dots,L-1\}$ be another index of colour $c$. Consider the quadruple
\begin{equation}\label{eq:quad}
  (x_1, x_2, x_3, x_4) = (x + qe,\; x + qf,\; y + qf,\; z + qe) \in X^4.
\end{equation}
Since $\widetilde{\chi}(x) = \widetilde{\chi}(y) = \widetilde{\chi}(z)$ and both $e$ and $f$ carry colour $c$, all four entries of \eqref{eq:quad} have colour $c$ under $\chi$.

For the same-shift pairs, $x + qe \neq z + qe$ and $x + qf \neq y + qf$ because $x, y, z$ are pairwise distinct. Since $L \le q$, the map $f \mapsto qf \pmod{q^2}$ is injective on $\{0,\dots,L-1\}$, so each of the four cross-shift equations $w = w'$ with $w \in \{x+qe, z+qe\}$ and $w' \in \{x+qf, y+qf\}$ admits at most one solution $f \in \{0,\dots,L-1\}$ (one of which is $f = e$). Excluding at most four indices from the at least five indices of colour $c$ leaves an admissible $f$ making the four coordinates in \eqref{eq:quad} pairwise distinct.

Evaluating $a'(q) = (1+4q, -1-3q, 1, -1-2q)$ on \eqref{eq:quad}, the unshifted sum is $(1+4q - 1 - 3q)x + y - (1+2q)z = qx + y - (1+2q)z \equiv 0 \pmod{q^2}$, and the shift sum is
\[
  qe\bigl((1+4q) + (-1-2q)\bigr) + qf\bigl((-1-3q) + 1\bigr) = q^2(2e - 3f) \equiv 0 \pmod{q^2}.
\]
Thus \eqref{eq:quad} is a monochromatic solution to $a'(q) \cdot (x_1,x_2,x_3,x_4) \equiv 0 \pmod{q^2}$ in $X^4$ with pairwise distinct coordinates.

Finally, each entry of $a'(q)$ is congruent to $\pm 1 \pmod q$ and is thus a unit modulo $q^2$. As integers, the four entries are distinct and span an interval of length $(1+4q) - (-1-3q) = 7q + 2 < q^2$ for $q \ge 8$, so they represent four pairwise distinct units modulo $q^2$. Table~\ref{tab:subsums4} records all fifteen nonempty subsums of $a'(q)$; each is a nonzero integer of absolute value at most $5q + 2 < q^2$ for $q \ge 8$, hence nonzero modulo $q^2$. For $q = 2^m$ ($m \ge 3$), odd subsums have $2$-adic valuation $0$, the sums $2+4q$ and $-2-5q$ have valuation $1$, and the remaining sums ($\pm q, -3q, \pm 2q$) have valuation at most $m+1 < 2m$, with $m+1$ attained by $\pm 2q$.
\end{proof}

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{cll}
\toprule
Size & Nonempty subsums of $a'(q)$ & $2$-adic valuation ($q = 2^m$, $m \ge 3$) \\
\midrule
$1$ & $1+4q,\; -1-3q,\; 1,\; -1-2q$ & $0,\; 0,\; 0,\; 0$ \\
$2$ & $q,\; 2+4q,\; 2q,\; -3q,\; -2-5q,\; -2q$ & $m,\; 1,\; m+1,\; m,\; 1,\; m+1$ \\
$3$ & $1+q,\; -1-q,\; 1+2q,\; -1-5q$ & $0,\; 0,\; 0,\; 0$ \\
$4$ & $-q$ & $m$ \\
\bottomrule
\end{tabular}
\caption{Nonempty coefficient subsums of $a'(q) = (1+4q, -1-3q, 1, -1-2q)$ and their $2$-adic valuations.}\label{tab:subsums4}
\end{table}

\section{Formal verification and small finite refutations}\label{sec:formal}

The complete proofs of Theorems~\ref{thm:three} and~\ref{thm:four}, Propositions~\ref{prop:ramsey} and~\ref{prop:ramsey-units}, and the literal fixed-arity refutations are formalized in Lean~4.33.1 (Mathlib commit \texttt{0df444a3}) with no \texttt{sorry} or custom axioms across fourteen modules in \texttt{ModularFibers} and \texttt{RamseyThreeUnits}:
\begin{itemize}[leftmargin=1.8em, itemsep=0.15em]
  \item \emph{Fourier estimates and fibres:} \texttt{Fourier.lean}, \texttt{Transforms.lean}, \texttt{Arcs.lean}, \texttt{Counts.lean}, \texttt{Packing.lean}, and \texttt{Grid.lean} prove character orthogonality, Fourier inversion, Parseval's identity ($\sum_k |\sum_x f(x)\overline{e_k(x)}|^2 = q\sum_x |f(x)|^2$), Lemma~\ref{lem:shift}, circle-arc binning, translation averaging, and Theorem~\ref{thm:fibres} (\texttt{colored\_fibres}).
  \item \emph{Rows, lifting, and refutations:} \texttt{Rows.lean}, \texttt{Digits.lean}, \texttt{Lifting.lean}, \texttt{Applications.lean}, and \texttt{Conjectures.lean} (bundled in \texttt{Fibers.lean}) link integer and residue-ring $2$-adic depth for $j \le r$, proving the uniform theorems (\texttt{prime\_\allowbreak three\_\allowbreak eventually}, \texttt{dyadic\_\allowbreak three\_\allowbreak eventually}, \texttt{prime\_\allowbreak four\_\allowbreak eventually}, \texttt{dyadic\_\allowbreak four\_\allowbreak eventually}) and fixed-arity negations (\texttt{not\_\allowbreak fox\_\allowbreak kleitman\_\allowbreak three}, \texttt{not\_\allowbreak milicevic\_\allowbreak three}, \texttt{not\_\allowbreak fox\_\allowbreak kleitman\_\allowbreak four}, \texttt{not\_\allowbreak milicevic\_\allowbreak four}).
  \item \emph{Ramsey constructions:} \texttt{RamseyComparison.lean} establishes Proposition~\ref{prop:ramsey} for $(1,1,-1-p)$ (\texttt{ramsey\_prime\_units}), and \texttt{RamseyThreeUnits.lean} establishes both parts of Proposition~\ref{prop:ramsey-units} for $(1,1+q,-1-2q)$ (\texttt{row\_conditions}, \texttt{dyadic\_depth}, \texttt{prime\_square}, \texttt{dyadic\_square}).
\end{itemize}
Running \texttt{python3 scripts/verify.py} rebuilds all fourteen modules cleanly, audits all $39$ declarations against Lean's standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), and replays both individual modules and the umbrella environment into a fresh kernel.

Monochromatic solutions already emerge at tiny moduli for three colours. When $q = 5$, $(\Z/25\Z)^\times$ has $20$ elements and $5x + y - 11z \equiv 0 \pmod{25}$ admits $240$ unordered pairwise-distinct triples ($60$ variables, $740$ clauses, DRAT-verified). When $q = 8$, the $48$ residues modulo $64$ indivisible by $4$ yield $1{,}776$ unordered pairwise-distinct triples of $8x + y - 17z \equiv 0 \pmod{64}$ ($144$ variables, $5{,}376$ clauses, DRAT-verified). All Lean sources, logs, Python checks, and DRAT certificates are in the \href{https://github.com/zxcipo753/modular-rado-counterexamples}{source repository} and on \href{https://doi.org/10.5281/zenodo.24776930}{Zenodo} (Concept DOI \texttt{10.5281/zenodo.24776930}).

\section*{Author contributions and use of AI}

Peiwei Wu and Qian Peng directed the investigation towards the modular boundedness conjectures, requested distinct unit coefficients and pairwise distinct solution coordinates, and reviewed parts of the mathematical arguments and formal statements. Codex assisted with the constructions, source comparisons, computational checks, Lean~4 formalization, and drafting. Google Gemini assisted with verification review and manuscript editing.

\end{document}